\documentclass[11pt]{article}
\usepackage[margin=.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor,hyperref}
\definecolor{accent}{HTML}{075D67}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={Exponential decay for real confined convex height models at every temperature},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}
\title{Exponential decay for real confined convex height models at every temperature}
\author{Daniel Cahill\\[-.2em]\small Independent researcher\\[-.2em]\small
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}
\enspace$\cdot$\enspace
\href{https://orcid.org/0009-0009-0829-9389}{ORCID 0009-0009-0829-9389}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We answer the exponential-decay question posed by Mihailescu and Peled
for the real confined height model in any dimension $d\ge2$, at every
inverse temperature $\beta>0$, with a finite even convex interaction
$W$ on $[-2,2]$. If $C=2d\beta(W(2)-W(0))$, our negative mass allowance
is $\rho_0=e^{-C}/4$. For every $\rho> -\rho_0$ there is exactly one
infinite-volume Gibbs measure, and correlations of all bounded measurable
local observables satisfy the exponential estimate in their Eq.~(1.7).
The proof establishes a uniform one-site quantile contraction by comparing
translated densities, including both extra interval tails, without
differentiating $W$. A common-noise checkerboard coupling and a whole-block
density comparison give the required measurable-observable bound. The
accompanying Lean 4 project checks the full Gibbs-measure statement,
including existence, uniqueness, the explicit allowance, and the original
covariance inequality.
\end{abstract}

\section{Model and result}
Write $S=[-1,1]$, $\Omega=S^{\Z^d}$, and $x\sim y$ for nearest neighbours.
Let $W:[-2,2]\to\R$ be finite, even and convex. We do not assume
differentiability or continuity at the endpoints. For a finite
$\Lambda\subset\Z^d$ and exterior configuration $\eta$, let
$\gamma_\Lambda^\eta$ be the Gibbs distribution on the spins of $\Lambda$,
whose density with respect to the product Lebesgue measure is
proportional to
\[
 \exp\left\{-\beta\sum_{\substack{\{x,y\}:x\sim y\\
             \{x,y\}\cap\Lambda\ne\varnothing}}
      W(\sigma_x-\sigma_y)-\rho\sum_{x\in\Lambda}\sigma_x^2\right\},
\]
where exterior spins are fixed to $\eta$. Each undirected edge is counted
once. We also use $\gamma_\Lambda^\eta$ for the resulting law on $\Omega$
with this fixed exterior. A Gibbs measure $\mu$ is a Borel probability
measure on $\Omega$ with these conditional distributions for every finite
$\Lambda$ (the Dobrushin--Lanford--Ruelle equations).

Mihailescu and Peled \cite{MP}, after their uniqueness theorem for the
real confined model, ask whether one has exponential decay in the sense
of Eq.~(1.7), including a negative interval of mass parameters. The
following result proves precisely this form, not merely a bound on
the spin two-point function.

\begin{theorem}\label{thm:main}
For every $d\ge2$, $\beta>0$ and finite even convex $W$ as above, put
\[
 C=2d\beta\bigl(W(2)-W(0)\bigr),\qquad \rho_0=\frac{e^{-C}}4.
\]
For every $\rho> -\rho_0$ there exists a unique Gibbs measure $\mu$.
Put
\[
 \kappa=1-\frac{e^{-2(C+|\rho|)}}8,\qquad
 c_1=e^{2(C+|\rho|)}\left(2+\frac{4C}{\kappa}\right),
 \qquad c_2=-\log\kappa .
\]
These constants are positive. For all finite supports $A,B\subset\Z^d$
and all bounded Borel measurable observables $f,g$ on those supports,
\begin{equation}\label{eq:17}
 |\operatorname{Cov}_\mu(f,g)|\le
 \|f\|_\infty\|g\|_\infty
 c_1^{|A|+|B|}e^{-c_2\dist(A,B)} .
\end{equation}
The distance is nearest-neighbour graph distance (the $\ell^1$ distance),
minimized over the two supports. For an empty support the covariance is
zero.
\end{theorem}

The earlier uniqueness result in \cite[Theorem~1.11 and
Section~5.3]{MP} is prior work. Their discussion also distinguishes the
quadratic and discrete confined models and other earlier special cases.
Coupled-update sufficient conditions for exponential decay, including
measurable spins, are classical; see Weitz \cite[Section~4.1]{Weitz}.
The new model-specific step here is the uniform quantile contraction
through the negative interval for general finite even convex $W$,
together with the density comparison giving the full form
\eqref{eq:17}. The general coupling method is not claimed as new.

\section{The one-site contraction}
Subtract $W(0)$ and write $w=W-W(0)$, $D_W=W(2)-W(0)$. Convexity
and evenness imply $0\le w(t)\le D_W$ on $[-2,2]$, with $w$ nondecreasing
on $[0,2]$. Subtracting the constant changes each finite Hamiltonian by
a constant, independent of all spins. We may therefore use $w$ throughout.
The normalized one-site density for the $2d$ neighbour values
$\eta=(\eta_i)$ is
\[
 p_\eta(t)=Z_\eta^{-1}\exp\{-\beta\textstyle\sum_i
 w(t-\eta_i)-\rho t^2\},\qquad -1\le t\le1.
\]
It has uniform bounds
\begin{equation}\label{eq:bounds}
 m=\tfrac12e^{-C-|\rho|}\ \le p_\eta(t)\le M=\tfrac12e^{C+|\rho|}.
\end{equation}
Indeed, the numerator lies between
$e^{-C-\max(0,\rho)}$ and $e^{\max(0,-\rho)}$, and $Z_\eta$ is
between twice these bounds. Its cumulative distribution function is
continuous, strictly increasing from $0$ to $1$, with mass of
every interval of length $s$ lying between $ms$ and $Ms$.
Let $Q_\eta(u)$ be its unique inverse for $u\in[0,1]$.

\begin{lemma}\label{lem:contraction}
For all neighbour vectors $\eta,\xi\in[-1,1]^{2d}$ and $u\in[0,1]$,
\[
 |Q_\xi(u)-Q_\eta(u)|\le
 \kappa\max_i|\xi_i-\eta_i| .
\]
\end{lemma}
\begin{proof}
First suppose $0\le h\le1/8$ and $\xi_i-\eta_i\le h$ for all $i$.
Let $p=p_\eta$ on $[-1,1]$ and $s(t)=p_\xi(t+h)$ on
$[-1-h,1-h]$. For $-1\le x\le y\le1-h$,
convex monotonicity of increments gives
\[
 \sum_i\bigl[w(x+h-\xi_i)-w(x-\eta_i)\bigr]
 \le\sum_i\bigl[w(y+h-\xi_i)-w(y-\eta_i)\bigr].
\]
Every argument is in $[-2,2]$, and the increment
$h+\eta_i-\xi_i$ is nonnegative, so this statement also holds at
endpoints by convexity itself. The mass term contributes
$-2\rho h(y-x)\le4\max(0,-\rho)h$ to the log cross ratio. Thus
\begin{equation}\label{eq:cross}
 p(x)s(y)\le (1+\epsilon)s(x)p(y),\qquad
 \epsilon=e^{4\max(0,-\rho)h}-1 .
\end{equation}
Fix $u$ and set $x=Q_\eta(u)$, $y=Q_\xi(u)-h$.
If $x\ge1-h$, the common upper-tail mass $1-u$ gives
$m(1-x)\le M(1-h-y)$. Adding
$M(x-1+h)\ge m(x-1+h)$ yields
$M(x-y)\ge mh$.

Otherwise $x<1-h$. Define
\[
 \ell=\int_{-1-h}^{-1}s(t)\,dt,\quad
 r=\int_{1-h}^{1}p(t)\,dt,\quad
 b=\int_{-1-h}^{x}s(t)\,dt,\quad \Delta=b-u .
\]
Both $\ell,r\ge hm$, $r<1$, and $0\le u\le1-r$. Integrating
\eqref{eq:cross} on $[-1,x]\times[x,1-h]$ gives
\[
 u(1-b)\le(1+\epsilon)(b-\ell)(1-u-r).
\]
Substitute $b=u+\Delta$ and rearrange:
\[
 (1-r)\Delta\ge
 \ell(1-u-r)+ru-\epsilon(u+\Delta-\ell)(1-u-r).
\]
The first two terms are at least $(1-r)hm$. Also
$(u-\ell)(1-u-r)\le (1-r)^2/4\le(1-r)/4$.
Consequently
\[
 [1-r+\epsilon(1-u-r)]\Delta
 \ge(1-r)(hm-\epsilon/4).
\]
If $hm-\epsilon/4\ge0$, the positive coefficient first gives
$\Delta\ge0$, and since it is at most $(1-r)(1+\epsilon)$,
\begin{equation}\label{eq:massmargin}
 \Delta\ge\frac{hm-\epsilon/4}{1+\epsilon}.
\end{equation}

For $\rho\ge0$ this is at least $hm/8$ since $\epsilon=0$.
For $-e^{-C}/4<\rho<0$ set $a=-\rho$ and $z=4ah\le1/8$.
The elementary estimates $e^z\le(1-z)^{-1}\le8/7$ and
$e^{-a}\ge1-a\ge3/4$ give
\[
 \epsilon/4\le \frac{a h}{1-z}\le\frac27h e^{-C},
 \qquad\frac38e^{-C}\le m\le\frac12e^{-C}.
\]
In particular $hm-\epsilon/4\ge(5/56)h e^{-C}\ge0$, and
the right side of \eqref{eq:massmargin} is at least
$(5/64)h e^{-C}\ge hm/8$. Thus $y\le x$ and the shifted
density bound $M(x-y)\ge\Delta$ implies
$M(x-y)\ge hm/8$. This includes the upper-tail case.
Hence the one-sided estimate is
\[
 Q_\xi(u)-Q_\eta(u)\le h(1-m/(8M))=\kappa h .
\]
For a two-sided displacement at most $1/8$, interchange $\eta,\xi$ to
obtain the absolute-value bound. For an arbitrary pair interpolate
along sixteen equal steps along their line segment in the cube.
Since the maximum coordinate difference is at most $2$, each step
has displacement at most $1/8$. Summing gives the asserted global
bound with exactly the same $\kappa$.
\end{proof}

All of this concerns genuine densities, not derivatives or a
smooth approximation. In particular jumps at $\pm2$ cannot invalidate
the mass comparison. For later measurability use the bounded extension
\[
 \widetilde w(t)=w(\min\{|t|,2\});
\]
it equals $w$ on the entire physical interval and is Borel measurable.
The one-site quantile is jointly measurable: for fixed $t\in[-1,1]$
its sublevel event is $\{(\eta,u):u\le\int_{-1}^t p_\eta(s)\,ds\}$,
a measurable set.

\section{Finite and infinite Gibbs measures}
\subsection{Heat-bath sweeps}
Use the two parity classes of $\Z^d$. At each time a full sweep updates
all even sites and then all odd sites, using independent uniform
$[0,1]$ numbers at the sites and the appropriate conditional quantiles.
In a finite region $\Lambda$, the outside is not updated. Since
no two sites in a parity class are neighbours, conditional on the
other sites each parity class has a product of the one-site Gibbs
densities. It follows directly by integrating the finite product
density that each half sweep preserves $\gamma_\Lambda^\eta$.
Consequently a full sweep does too. More generally, if $A\subset\Lambda$,
the finite Gibbs distribution conditional on all spins outside $A$
is $\gamma_A$; this follows by cancelling all terms not incident to $A$
in the same finite density. These assertions also apply to arbitrary
finite sets, not just boxes.

For two copies using identical uniform random numbers at updated
sites, Lemma~\ref{lem:contraction} gives the pointwise update bound
\[
 |\sigma'_x-\tau'_x|\le\kappa\max_{y\sim x}|\sigma_y-\tau_y|.
\]
A full sweep on the entire lattice reduces the supremum distance
between configurations by a factor $\kappa$: after the even update
the even discrepancies are at most $\kappa$ times the preceding
supremum; after the odd update so are the odd discrepancies.

A localized version will also be used. Define the depth of a site
relative to $\Lambda$ recursively: depth at least $1$ means membership
in $\Lambda$; depth at least $j+1$ means membership and each neighbour
of depth at least $j$. For any two shared-noise finite evolutions with
arbitrary initial conditions and arbitrary fixed exterior, after
$n\ge j$ sweeps every site of depth at least $j$ has discrepancy
at most $2\kappa^j$. The assertion permits one evolution on the whole
lattice as well, or on a larger region than the common region.
For the induction, at the beginning of a sweep the discrepancy
bound at depth $j$ is already available. At an even site of depth $j+1$
it supplies the neighbour bound; at an odd site the even neighbours
are updated and satisfy at least the previous depth-$j$ bound.
Equivalently one may prove the induction for all depths at most $n$
simultaneously, applying the even update and then the odd one;
the shallower bounds are preserved because each such updated site
has neighbours at the preceding depth. This gives the stated
depth-$j+1$ bound. The zero-depth bound is always $2$.

\subsection{Existence and the DLR limit}
The spin cube is a countable product of compact intervals. On the
countable product probability space of uniform random variables for
all sites and past times, let $T_0,T_1,\ldots$ be independent full
lattice sweep maps (each uses its own uniforms). For a fixed starting
configuration $\mathbf0$ the backwards iterates
$X_n=T_0 T_1\cdots T_{n-1}(\mathbf0)$ have consecutive distances
at most $2\kappa^n$. In the uniform metric these form a Cauchy
sequence, since $0<\kappa<1$. They converge to a configuration $X$
in $\Omega$; the limit is measurable coordinatewise. Let $\mu$ be
its probability law.

For completeness, this construction gives the actual Gibbs
specification, not simply an invariant measure for a chosen dynamics.
Take finite boxes $\Lambda_m$ increasing to the lattice. Start the
finite dynamics there at its Gibbs law with fixed exterior and use
the same $n$ past sweeps, in the same order, as in $X_n$. Independence
of the initial spins and all sweep noises, and finite invariance,
preserve their Gibbs law. On every fixed finite set $A$, for any
$j\le n$ and all $m$ large enough so that every site of $A$ has depth
at least $j$, the discrepancy between this finite iterate and $X_n$
is at most $2\kappa^j$. Moreover the distance from $X_n$ to $X$ is at
most $2\kappa^n/(1-\kappa)$. Uniform continuity of every continuous
test on $[-1,1]^A$ therefore implies weak convergence of these finite
marginals to those of $\mu$. The convergence works with arbitrary
fixed exterior, uniformly in its values on each such test.

If $f$ is a continuous local function, then
$\eta\mapsto\gamma_\Lambda^\eta(f)$ is likewise a continuous local
function. It only uses the finitely many exterior-neighbour and
exterior-observable coordinates. To see continuity, use the bounded
extension $\widetilde w$. For almost every internal reference spin
vector all its coordinates are strictly between $-1$ and $1$.
Every potential difference of an edge touching $\Lambda$ therefore
lies strictly in $(-2,2)$, where finite convex $W$ is continuous.
For varying exterior coordinates the unnormalized density converges
pointwise almost everywhere and is dominated uniformly by the finite
energy bound; the normalizer is bounded away from zero.
Dominated convergence, also using continuity and boundedness of the
test, proves the assertion even with endpoint jumps of $W$.

For each fixed $\Lambda$, the finite Gibbs law on $\Lambda_m$
is invariant under resampling $\Lambda$ for all large $m$.
Pass to the limit for continuous local tests using the two
convergence assertions. The resampling of $\mu$ and $\mu$ itself
have equal integrals of all continuous cylinder tests and thus
equal finite-dimensional Borel marginals (continuous tests
determine finite Borel probability laws on the compact cube).
Cylinder sets generate the product Borel sigma algebra, so the two
measures are equal. For any bounded measurable $f$ and any bounded
measurable exterior function $g$, this equality applied to $fg$ gives
\[
 \int fg\,d\mu=\int g(\eta)\gamma_\Lambda^\eta(f)\,d\mu(\eta),
\]
since resampling leaves the exterior unchanged. This is the DLR
identity for every finite $\Lambda$.

\subsection{Uniqueness}
For any Gibbs law $\nu$, its expectation of a continuous local $f$
equals the average of $\gamma_{\Lambda_m}^\eta(f)$ over its own
exterior law. The preceding finite-marginal approximation is uniform
in exterior conditions, so this expectation converges to $\mu(f)$.
Thus $\nu$ and $\mu$ have equal finite-dimensional distributions and
are equal. This completes existence and uniqueness within the
literal original model.

\section{From shared sweeps to measurable correlations}
A discrepancy bound alone controls continuous tests, not arbitrary
measurable tests as required by Eq.~(1.7). We use a whole-block
density bound for the final comparison.

\begin{lemma}\label{lem:translation}
If $a,b\in[-1,1]$ and $\lambda_S$ is normalized Lebesgue measure on $S$,
then
\[
 \int_{-1}^{1}|w(s-a)-w(s-b)|\,d\lambda_S(s)\le D_W|a-b|.
\]
\end{lemma}
\begin{proof}
Write $V(t)=w(\max(0,\min(2,t)))$, a bounded nondecreasing function
with range $[0,D_W]$. Then $\widetilde w(t)=V(t)+V(-t)$.
For a translation by $h\ge0$, on any interval $[l,r]$,
\[
 \int_l^r(V(t+h)-V(t))\,dt
 =\int_r^{r+h}V(t)\,dt-\int_l^{l+h}V(t)\,dt
 \le hD_W.
\]
The difference is nonnegative. Apply the same estimate after reflection
to the second summand and use the triangle inequality. Divide by two
for normalized Lebesgue measure. The relevant arguments lie in
$[-2,2]$, so the extension has not changed the interaction.
\end{proof}

For a block $A$, put $E_A=|A|(C+|\rho|)$.
The normalized shifted Hamiltonian $H_A^\eta$ has absolute
value at most $E_A$ because at most $2d|A|$ edges have an endpoint
in $A$. Let $q_A^\eta$ be its density relative to the product
probability reference $\lambda_S^{\otimes A}$.
Suppose all exterior neighbours of $A$ differ by at most $D$
between $\eta$ and $\xi$. Only the boundary terms of the two
Hamiltonians differ. Lemma~\ref{lem:translation}, integration in
one internal coordinate at a time, and the bound on the number of
edges imply
\[
 \int |H_A^\eta-H_A^\xi|\,d\lambda_S^{\otimes A}
 \le C|A|D .
\]
The exponential map $H\mapsto e^{-H}$ is $e^{E_A}$-Lipschitz
on $[-E_A,E_A]$. Each normalizing integral is at least
$e^{-E_A}$ and the difference of the normalizers is at most the
$L^1$ difference of the raw densities. Normalization therefore gives
\begin{equation}\label{eq:TV}
 \int|q_A^\eta-q_A^\xi|\,d\lambda_S^{\otimes A}
 \le 2e^{2E_A} C|A|D .
\end{equation}
Indeed, if the raw densities are $a,b$ with integrals $Z_a,Z_b$,
then $\|a/Z_a-b/Z_b\|_1\le
(\|a-b\|_1+|Z_a-Z_b|)/Z_a$. No differentiability or
coupling theorem for conditional densities is required.

\begin{lemma}\label{lem:mixing}
If every site of $A\subset\Lambda$ has depth at least $r+1$ in
$\Lambda$, then for all boundary values $\eta,\xi$ and every Borel
measurable $f$ supported on $A$ with $|f|\le F$,
\[
 |\gamma_\Lambda^\eta(f)-\gamma_\Lambda^\xi(f)|
 \le 4F e^{2E_A}C|A|\kappa^r .
\]
\end{lemma}
\begin{proof}
Start two finite Gibbs samples, with the indicated boundaries,
independently of the common sweep noises, and run $r+1$ full
checkerboard sweeps. Their individual laws remain unchanged.
All exterior neighbours of $A$ have depth at least $r$
(with depth zero allowed), so the localized discrepancy bound is
$D=2\kappa^r$. In each state resample all of $A$ conditionally;
the expected value of this resampling equals the original finite
Gibbs expectation, by finite consistency. Its two possible
conditional means given the coupled states differ by at most
$F$ times the right side of \eqref{eq:TV}. Averaging this bound
proves the lemma.
\end{proof}

To conclude, write $R=\dist(A,B)$ and suppose first both supports
are nonempty with $R>0$. Put $r=R-1$ and take $\Lambda$ to consist
of sites within distance $r$ of $A$. This is finite, disjoint from
$B$, and every site of $A$ has depth at least $r+1$.
Let $F=\|f\|_\infty$, $G=\|g\|_\infty$.
By the DLR equation the infinite-volume expectation of $f$ is the
average of $\gamma_\Lambda^\xi(f)$ over $\mu(d\xi)$.
Lemma~\ref{lem:mixing} therefore bounds
$|\gamma_\Lambda^\eta(f)-\mu(f)|$ uniformly in $\eta$.
Since $g$ is exterior to $\Lambda$, the same DLR equation gives
\[
 |\operatorname{Cov}_\mu(f,g)|
 =\left|\int g(\eta)[\gamma_\Lambda^\eta(f)-\mu(f)]\,d\mu(\eta)\right|
 \le 4FG e^{2|A|(C+|\rho|)}C|A|\kappa^{R-1}.
\]
Let $K=2+4C/\kappa$ and $E=e^{2(C+|\rho|)}$.
For integers $a=|A|,$ $b=|B|\ge1$, one has $a\le2^a\le K^a$,
$4Ca/\kappa\le K^{a+b}$ and $E^a\le E^{a+b}$.
Consequently the last bound is at most
$FG(EK)^{a+b}\kappa^R$, exactly \eqref{eq:17}. If $R=0$,
the trivial covariance bound $2FG$ suffices since $c_1\ge2$.
Empty supports give a constant observable and covariance zero.
The physical graph distance equals $\ell^1$: each unit edge changes
coordinate distance by at most one, and successive steps toward the
target in any unequal coordinate attain that lower bound.
This completes the proof of Theorem~\ref{thm:main}.

\section{Formal verification and scope}
The source-only project pins Lean 4.19.0 and Mathlib. In namespace
\texttt{Confined}, \texttt{original\_question} proves the full theorem
and \texttt{literal\_original\_question} proves it for the original
unshifted Hamiltonian and product Lebesgue normalization.
\texttt{EndpointAudit.lean} additionally checks the fully expanded theorem
\texttt{physical\_exact\_exp\_decay}, with the interaction, measure and
observable quantifiers, and \texttt{l1\_is\_graph\_distance}.
The proof defines finite Gibbs laws, independent space-time randomness,
sweep laws, infinite product limit, DLR consistency and the whole-block
comparison within Lean. Core lemmas include
\texttt{quantile\_contraction}, \texttt{limitLaw\_Gibbs},
\texttt{Gibbs\_unique}, \texttt{finite\_boundary\_stability}
and \texttt{Gibbs\_Eq17}. The archive includes source, dependency pins,
reproduction instructions and kernel audits.
The final statements use only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}; no unverified computations or Gibbs-existence
or mixing axioms are assumed. No claim is made outside the stated mass
interval or for infinite-valued interactions.

\paragraph{AI-use disclosure.}
Research direction is by Daniel Cahill; mathematical derivation,
formalization and manuscript preparation used AI assistance.
The kernel-checkable source and ordinary proof are supplied so that
the result can be assessed and reproduced independently.

\end{document}